\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools,graphicx}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}

\DeclareRobustCommand{\AuthorName}{\texorpdfstring{\includegraphics[height=9pt]{author-name.pdf}}{}}
\title[Fuglede's conjecture with a terminal prime]{Fuglede's conjecture in three-prime cyclic groups with one odd prime of exponent one}
\author{\AuthorName}
\date{December 2026}
\hypersetup{pdftitle={Fuglede's conjecture in three-prime cyclic groups with one odd prime of exponent one},pdfauthor={}}
\begin{document}
\begin{abstract}
Let $s,q,r$ be distinct primes, with $s$ odd, and let $b,c\geq 1$. We prove that every nonempty spectral subset of $\Z/(s q^b r^c)$ tiles the group by translations, and conversely. In particular, the equivalence holds in $\Z/(p^a q^b r)$ for $p<q<r$, arbitrary positive exponents $a,b$, including $p=2$. No restriction on the size of the set or on the relative sizes of the primes is imposed. The main new ingredient is a weighted Fourier row-rank theorem in two-primary groups that is stable under reduction at every foreign prime. It converts the terminal prime fibre identities into genuine smaller spectral pairs, with no prior cardinality divisibility assumption. Common complements of the smaller spectra then lift to the original pair. A companion Lean~4 development formalizes both implications for the standard cyclic characters and genuine unique translational tilings.
\end{abstract}
\maketitle

\section{Introduction}
For a finite cyclic group, the discrete Fuglede conjecture asks whether a set admits an orthogonal basis of characters exactly when it tiles by translations. We identify a cyclic group of order $N$ with $\Z/N\Z$ and its dual with the same group. A spectral pair is a pair of nonempty sets $X,Y$ of equal size $n$ for which the matrix of character values, divided by $\sqrt n$, is unitary. A tiling $X\oplus D=G$ means that each element of $G$ has a unique representation as a sum of one point of $X$ and one point of $D$.

\begin{theorem}\label{thm:main}
Let $s,q,r$ be pairwise distinct primes, $s$ odd, and $b,c\geq 1$. In the cyclic group of order $s q^b r^c$, a nonempty set is spectral if and only if it tiles by translation. In the forward direction a common tiling complement may be chosen for all sets with a fixed spectrum.
\end{theorem}
\begin{corollary}
For any primes $p<q<r$ and integers $a,b\geq1$, Fuglede's conjecture holds in $\Z/(p^a q^b r)$. This includes $p=2$ without any large-prime threshold.
\end{corollary}
The unrestricted two-primary theorem was proved by Song and Wang \cite{songwang}; their theorem is used as an endpoint. Uyar's recent work \cite{uyar} obtains the equivalence for a family with one repeated prime and arbitrary square-free cofactor and a second repeated prime subject to explicit size inequalities. The tile-to-spectral implication is also available in full generality from Hu, Li, Wang, Wang, Wu and Zhu \cite{hulietal}; for correspondence with our formalization we give a terminal-coordinate proof of the reverse direction below, using the classical two-primary tiling criterion of Coven and Meyerowitz \cite{cm}.

The forward argument is organized around two facts. First, a Fourier matrix whose rows are orthogonal against a positive integer measure on two-primary coordinates retains its full row rank after reduction at any prime foreign to those coordinates. Second, the resulting ranks force balanced fibres and invertible blocks at the single-level odd prime. The proof tolerates both a prime dividing and a prime not dividing the original point count, and does not presume divisibility by the group order. The subsequent common-complement argument is independent of how the two-primary endpoint is proved.

\section{Conventions and cyclotomic preliminaries}
Write $C_{p^a}=\Z/p^a\Z$. By the Chinese remainder theorem we work in $C_s\times H$, where $H=C_{q^b}\times C_{r^c}$, using the standard coordinate characters. As usual the dual-side CRT map absorbs the unit factors in the cyclic pairing; this has no effect on orthogonality or tiling of the point set. Put $\zeta_M=\exp(2\pi i/M)$. Digits are indexed from the lowest native digit: a prefix through depth $h$ is the residue modulo $p^h$. The first differing native digit at depth $d$ corresponds to a difference of order $p^{a-d+1}$. A top line varies the highest native digit only; a penult prefix fixes all digits except that highest one.

For an integer mask $F$ on a cyclic group, vanishing at one character of order $d$ implies vanishing at all characters of order $d$, by irreducibility of $\Phi_d$ and Galois conjugation. If $M$ is coprime to $p$, the minimal polynomial of a primitive $p^j$-th root over $\Q(\zeta_M)$ is $\Phi_{p^j}$. Comparing its repeated $p$ terms in the relative basis shows that a weighted sum of primitive $p^j$-characters vanishes if and only if, in each prefix through $j-1$, the $p$ child weight sums agree. The weights may belong to the coprime cyclotomic field. In particular, restricting to any shorter prefix preserves the zero. In distinct primary coordinates these relative comparisons may be performed successively.

For a positive integer count measure, each distinct pure order $p^j$ in the zero set contributes a factor $p$ to the cardinality. For a set $A\subset H$, let $I_q,I_r$ be its pure prime-power zero orders. The Coven--Meyerowitz conditions in these coordinates are
\begin{equation}\label{eq:cm}
 |A|=q^{|I_q|}r^{|I_r|},\qquad
 \widehat{1_A}(\xi)=0\quad\text{at every mixed order }q^i r^j,
 \ i\in I_q,\ j\in I_r.
\end{equation}
In a cyclic group with at most two primary coordinates every tile has these conditions \cite{cm}. The sufficient direction follows directly by taking a digit-box complement whose free native depths are the complements of the pure order lists, and multiplying Fourier masks. The reflected digit box likewise gives the ordinary spectrum for a set satisfying the conditions.

\section{A foreign-characteristic rank theorem}
Let $H=C_{q^b}\times C_{r^c}$ with distinct primes $q,r$ and nonnegative exponents. Let $\mu$ be a nonnegative integer measure with nonempty support $S$. Let $k$ be a splitting field of characteristic zero or characteristic $\ell\ne q,r$, with faithful roots of the respective prime-power orders. We evaluate Fourier coefficients in $k$ via compatible roots. All complex zero-order statements are made before reduction. The use of characteristic $\ell$ below can be at every residue place of the cyclotomic integer ring, including conjugate places.

\begin{theorem}[Weighted full row rank]\label{thm:rank}
If $E\subset H$ consists of distinct frequencies with pairwise complex $\mu$-weighted orthogonality, then the Fourier matrix on $E\times S$ has rank $|E|$ over $k$. No hypothesis is made on the total weight of $\mu$ or on its divisibility by $\ell$.
\end{theorem}
We prove it together with the following separation statement.
\begin{lemma}[Native category separation]\label{lem:categories}
Partition a set of distinct frequencies by their lowest native $r$-digit. If frequencies from different categories are complex $\mu$-weighted orthogonal, then the $k$-linear Fourier spans of the categories on $S$ are direct. The analogous statement holds with $q$ and $r$ interchanged.
\end{lemma}
\begin{proof}[Proof of Theorem~\ref{thm:rank} and Lemma~\ref{lem:categories}]
We use simultaneous induction on $b+c$.

\emph{One-primary case.} In one primary group, let $T$ be the collection of orders of comparisons between frequencies in different categories (for full rank partition into singleton categories). All these orders are pure zeros. At each target parent associated to an order in $T$, every actual occupied prefix has all children present, by positive weighted child balance. Starting at the root, keep all children at these selected target depths and choose one occupied child at every other depth. The choices can keep any prescribed support point. This gives a genuine homogeneous subset $S'$ of $S$.

Consider a relation between character functions from the categories on $S'$. At the earliest source digit, if its reflected target top depth is selected, the target top siblings permit inverse native Fourier transformation (the prime is invertible in $k$), separating all source lowest digits. Divide each separated character by a common lowest-digit character and recurse on the shorter primary group. If that target top depth is not selected, then any source predecessor containing more than one category has only one occupied lowest child: otherwise a cross-category comparison would have the forbidden order. Strip the common digit and recurse, using the single retained top sibling over each target predecessor. A predecessor containing only one category needs no further separation. At the end, every category contribution on $S'$ vanishes separately. Since $S'$ can be chosen to contain each prescribed point of $S$, the result holds on all $S$. Singleton categories give full row rank. This also deals with a trivial coordinate.

\emph{The category induction.} For the $r$-category statement, assume at least two categories represented. If every comparison between different $r$ lowest digits has identical $q$ lowest digits, all frequencies have a common $q$ lowest digit. Indeed, any variation within one category would conflict with a frequency of another. Strip that common digit, project the measure by aggregating the reciprocal top digit, and use induction on $b+c-1$. The common character is a harmless column gauge.

Otherwise some cross-category comparison differs in both lowest digits. Orthogonality at the full mixed order $q^b r^c$ implies an additive table at every literal target penult pair: its native $q\times r$ top-digit counts have the form
\begin{equation}\label{eq:additive}
 m_{ij}=a_i+b_j.
\end{equation}
Here is the direct coefficient argument. Write the target coordinates as $g+q^{b-1}i$ and $h+r^{c-1}j$. Relative bases separate $g,h$ over $\Q(\zeta_q,\zeta_r)$. At each $g,h$, eliminate the last primitive root in each prime alphabet using its sum-zero relation. The surviving tensor basis forces each anchored contrast
\[
 m_{ij}-m_{i,r-1}-m_{q-1,j}+m_{q-1,r-1}=0.
\]
This is exactly \eqref{eq:additive}. Shift the constants so that $\min a_i=0$. Since $m_{ij}\geq0$, both vectors can be taken nonnegative and integral. Thus the measure is the sum $\mu_Q+\mu_R$ of positive integer weighted full $q$ top lines and full $r$ top lines; overlap of their supports is allowed.

On a complete $r$ line, Fourier inversion on its native siblings separates source $r$ categories directly. On a complete $q$ line it first separates source $q$ lowest digits. Fix one such digit $i$ and consider the remaining frequencies with it. Within this digit the cross-$r$-category complex orthogonality remains true against $\mu_Q$: the $\mu_R$ contribution vanishes automatically by its full $r$ lines. Strip $i$ and pass to the weighted measure on the actual bases of the $q$ lines in the smaller group $C_{q^{b-1}}\times C_{r^c}$. The cross-category zero sums for that smaller measure are the old $\mu_Q$ sums divided by $q$. Induction separates the $r$ categories on those bases, and then on each entire line. Summing back over $i$ proves their separation on $\mu_Q$, and hence on $S$. This proves Lemma~\ref{lem:categories}; the other axis is symmetric.

\emph{The full rank induction.} If no pair of frequencies differs in both native lowest digits, their projected lowest-digit pairs form a coordinate-intersecting family in a product of two alphabets. Such a family is contained in a row or in a column: two points sharing one coordinate and differing in the other force every third point to share their common coordinate. Hence one lowest digit is fixed, and we compress and recurse.

Otherwise the full mixed zero again gives \eqref{eq:additive}. On $q$ lines native Fourier separation followed by the smaller $r$-category lemma splits any putative relation by the fixed joint lowest-digit pairs $(i,j)$. On $r$ lines the dual argument does the same. For each joint pair its relation vanishes on the full support. Compress both fixed lowest digits and the reciprocal top digits. The projected full measure preserves the internal complex orthogonality and distinctness of the retained frequencies. The smaller full row-rank theorem forces all coefficients of the relation to be zero. This completes both inductions.
\end{proof}

\section{Terminal odd prime: the coprime cardinality case}
\begin{lemma}\label{lem:absent}
Let $s$ be odd and coprime to $|H|$. If $(X,Y)$ is a genuine spectral pair in $C_s\times H$ of size $n$ with $s\nmid n$, the projections onto $H$ on both sides are injective and form a genuine spectral pair.
\end{lemma}
\begin{proof}
In the column coordinate space, let $P_i$ be the projection onto the normalized (conjugated, when using column-vector convention) source rows having native $s$ tag $i$, and let $E_t$ be the physical target-tag masks. Write $D=\sum_t\zeta_s^t E_t$, choosing the harmless inverse convention consistently. Set $A_i=D^{-i}P_iD^i$. These projections have entries in $K=\Q(\zeta_{|H|})$. For $i\ne j$, original row orthogonality gives $A_iD^{j-i}A_j=0$. By relative prime Galois conjugation and the inverse finite Fourier transform,
\begin{equation}\label{eq:relative-proj}
 A_iE_tA_j=A_iA_j/s\quad\text{for every }t.
\end{equation}
Completeness $\sum_i D^iA_iD^{-i}=I$, restricted to off-diagonal physical target-tag blocks, gives by the relative coefficient law that $A_i-A_j$ commutes with every $E_t$.

We show $A_i,A_j$ commute. For two projections $A,B$ put $L=A-B$ and $C=A+B-I$. Then $LC=-CL$ and $C^2=I-L^2$. On a nontrivial pair of eigenspaces of $L$ with eigenvalues $u,-u$, $0<u<1$, identify them by $C/\sqrt{1-u^2}$. In this representation, writing $v=\sqrt{1-u^2}$, their blocks are
\[
 A=\tfrac12\begin{pmatrix}1+u&v\\v&1-u\end{pmatrix},\qquad
 B=\tfrac12\begin{pmatrix}1-u&v\\v&1+u\end{pmatrix}.
\]
Every $E_t$ is block diagonal with projector blocks on the two eigenspaces. The top-left block of \eqref{eq:relative-proj} gives $E_t^++E_t^-=2I/s$. For odd $s>2$ this cannot be the sum of two orthogonal projections (if either is nonzero its unit vector has expectation at least one, and if both zero the right side is nonzero). Thus $L$ has only eigenvalues $0,\pm1$. Since $C$ vanishes on the $\pm1$ eigenspaces and $L$ vanishes on the zero eigenspace, $LC=CL=0$ and the projections commute.

Let $B_0$ be the actual raw matrix obtained by erasing $s$-phases, retaining both sets of original row and column labels temporarily. Reduce the original Fourier Gram identity at a prime above $s$ in the cyclotomic field. The $s$-root becomes one, and $n$ is a residue unit. Thus $B_0B_0^*\equiv nI$ there, implying invertibility of $B_0$ over characteristic zero. The ranges of the dephased row projections $A_i$ consequently have direct sum. Commuting projections with zero intersection are mutually orthogonal. Within each tag dephasing already preserves orthonormality. It follows that $B_0/\sqrt n$ is unitary. Repeated projected labels would create identical rows or columns; hence the projected sets are injective and genuine.
\end{proof}

When $H$ is two-primary, its ordinary spectral-to-tiling theorem gives a complement of the projected set. Since each original shore is a graph over its injective projection, the product of a horizontal complement with all of $C_s$ is a genuine complement upstairs. The same argument works for every mate of a fixed spectrum provided the smaller complement is common.

\section{Terminal odd prime: the divisible cardinality case}
\begin{lemma}[Genuine horizontal charts]\label{lem:present}
Let $H$ have at most two primary coordinates, and let $s$ be an odd prime coprime to $|H|$. If a genuine spectral pair $X,Y$ in $C_s\times H$ has size $n$ divisible by $s$, all $s$ literal charts on both shores have size $m=n/s$, and every pair of charts, one from each shore, is a genuine ordinary spectral pair in $H$.
\end{lemma}
\begin{proof}
For $l,j\in C_s$, let $M_{lj}$ be the raw horizontal Fourier matrix from the actual source chart $X_l$ to the actual target chart $Y_j$. Let $M_l$ concatenate these matrices over $j$, and let $N_j$ stack them over $l$. Within a literal chart the horizontal labels are distinct. Regard the horizontal targets (respectively sources) as an integer counting measure with repetitions. Their actual complex orthogonality on each source (respectively target) chart is the hypothesis of Theorem~\ref{thm:rank}. Thus at every residue place above $s$, $M_l$ has full row rank $m_l=|X_l|$, and $N_j$ full column rank $b_j=|Y_j|$. Their algebraic adjoints have the same ranks: use the theorem at the conjugate residue place, not a putative finite-field conjugation.

By relative $s$-cyclotomic comparison in the original character matrix,
\begin{align*}
 M_{lj}M_{l'j}^*&\text{ is independent of } j\quad(l\ne l'),\\
 M_{lj}^*M_{lk}&\text{ is independent of } l\quad(j\ne k).
\end{align*}
These equalities include zero-sized charts and hold before reduction. Over characteristic $s$ we obtain $N_j^*N_k=0$ for every $j,k$: for equal $j,k$ the original own-tag column Gram is $nI$, and otherwise the sum of $s$ equal terms vanishes. Write $Q_j=N_jN_j^*$. Then $Q_jQ_k=0$ for all $j,k$, while $\operatorname{im}Q_j=\operatorname{im}N_j$ because $N_j^*$ has full row rank. Also the off-diagonal physical source-tag blocks of $Q_j$ are independent of $j$.

For two indices $j,k$, set $\Delta=Q_j-Q_k$. It is block diagonal by source tags and annihilates every $Q_t$. Its $l$-block therefore annihilates the projection of $\operatorname{im}Q_t$ onto the literal source chart $l$, namely $\operatorname{im}M_{lt}$. These images over all $t$ span the entire chart by full row rank of $M_l$. Hence $\Delta=0$: all $Q_j$ agree. At least one is nonzero, and their ranks are their respective $b_j$. Thus all $b_j=m=n/s>0$. For each source $l$, the projection of the common image of the $Q_j$ is the image of each $M_{lj}$, and the union of these projections spans the source chart. Consequently every $M_{lj}$ has full row rank $m_l\leq m$. Since $\sum_l m_l=n=sm$, every $m_l=m$ and each block is square and invertible, also over $\C$.

Fix two target charts $j,k$. Define complex invertible matrices $T_l=M_{lj}^{-1}M_{lk}$. The original cross-source equalities give $T_l T_{l'}^*=I$ for $l\ne l'$. Since $s\geq3$, choosing a third index shows that all $T_l$ agree, and their common value is unitary. It follows that $M_{lj}M_{lj}^*=M_{lk}M_{lk}^*$ for all $j,k$. Summing the original within-source row Gram over the $s$ charts gives $nI$, so each block Gram is $mI$. This proves that every literal horizontal chart pair is an ordinary spectral pair.
\end{proof}
The two-primary endpoint \cite{songwang} now implies $m\mid |H|$. In particular, although we started with arbitrary multiples of $s$ in the point count, we have proved $s\nmid m$. We have not yet assumed or inferred that the horizontal complements of different charts coincide; that is the task of the next section.

\section{A common complement for the horizontal mates}
We use the following ordinary two-primary geometric consequence of CM. The pure order lists here are orders of mask zeros, not their reflected depths on a spectrum.
\begin{proposition}\label{prop:common}
Let $A\subset C_{q^b}\times C_{r^c}$ satisfy the conditions \eqref{eq:cm}. There is a single digit-box complement that tiles the group with every genuine spectrum $B$ of $A$ of size $|A|$. It depends only on the pure order lists of $A$.
\end{proposition}
\begin{proof}
Let $I,J$ be those pure lists and let $D$ be the digit box in the two primary coordinates whose free physical depths are respectively the complements of $I,J$. The Fourier sufficiency of CM gives $A\oplus D=H$: the nontrivial nonzero moments of $D$ lie precisely at products of selected pure orders, where $A$ vanishes, and the sizes multiply to $|H|$. The same is true for $uD$ for every cyclic group unit $u$, because the orders of Fourier zeros of $D$ are preserved by units.

Consequently for any two distinct points of $A$, at least one nonzero first differing physical depth is selected in $I$ or $J$. Otherwise build a difference of two words in $D$ with those same first differing depths using a single free digit in each differing axis, and use independent primary units to send this difference to the original one. This contradicts the uniqueness of $A\oplus uD$. In particular the selected-digit map on $A$ is injective and, by the size $q^{|I|}r^{|J|}$, bijective onto the whole selected alphabet product.

We claim that no ordinary mixed zero of $A$ has both component orders unselected. Suppose that the orders $q^i,r^j$ are both unselected and this mixed order is a zero. Relative tensor comparison as in \eqref{eq:additive} makes every actual child-count table, at literal predecessor prefixes of depths $i-1,j-1$, additive.

Fix lower selected words on the two axes through these predecessor depths, and let $E$ be the actual subset with those words. Its size is $q^U r^V$, where $U$ and $V$ are the numbers of selected depths above $i,j$ respectively. The projection of $E$ to the literal two prefixes through $i,j$ is coordinate-intersecting: if a pair differs in both prefixes, each first differing depth is unselected since the lower selected words agree; this contradicts the difference property just proved. Thus one of the two prefixes is fixed on $E$.

Assume it is the $q$ prefix. Every literal predecessor chart in $E$ is supported in one $q$ row. An additive table supported in one row has identical entries across that row (compare an empty row), so its $r$ child counts are all equal. On the other hand, fix a complete selected $q$ word extending the chosen lower one. Every point of $E$ with that full word has the same literal $r$ prefix through $j$: two having different such prefixes would differ first only at an unselected depth of $r$ and at an unselected depth of $q$, if nontrivial. The full selected tuple bijection implies that a complete $q$ word contributes exactly $r^V$ points, all with that same $r$ prefix. Hence each native $r$ child count in each chart of $E$ is a multiple of $r^V$. Equality across the $r$ children implies $r^{V+1}\mid |E|$, contrary to $|E|=q^U r^V$. The case of a fixed $r$ prefix is symmetric, with the contradiction $q^{U+1}\mid |E|$. This proves the claim.

For any genuine spectrum $B$ of $A$, its nonzero differences lie in the ordinary Fourier zero set of $A$. Pure difference orders are selected; the claim shows that a mixed difference must have at least one selected component order. Reflect these order lists to physical source digits in $B$, and take the digit box $D_H$ freeing exactly the other depths. The difference-order condition excludes every nonzero difference of a mate from $D_H-D_H$, and the cardinality product is $|H|$. Hence every such $B$ tiles with this same $D_H$.
\end{proof}

\section{Forward assembly}
For an actual spectral pair in $C_s\times H$, apply Lemma~\ref{lem:absent} if $s\nmid n$. The projected fixed spectrum in $H$ satisfies CM by the ordinary two-primary spectral-to-tiling theorem and \cite{cm}. By Proposition~\ref{prop:common}, a common horizontal complement lifts as its product with $C_s$ to every mate of the fixed original spectrum.

If $s\mid n$, Lemma~\ref{lem:present} yields all actual horizontal chart pairs, of size $m=n/s$ and with $s\nmid m$. Fix the target chart $Y_0$. This is an ordinary spectral set and tile in $H$, hence CM. Every source chart $X_l$ is a genuine spectrum of this same $Y_0$. Proposition~\ref{prop:common} supplies a single common $D_H$, and $\{0\}\times D_H$ is a literal complement of the original $X$, by keeping its $s$-coordinate unchanged in each sum. The same construction works on every mate of the fixed $Y$ (its size determines the same case and its chart is fixed). No problem of synchronizing independently chosen complements occurs.

In fact $X$ satisfies CM: the canonical $D_H$ has nonzero Fourier values exactly on products of the reflected selected horizontal orders. Tiling against this fixed box forces all corresponding pure and mixed zeros in every $X_l$, with exactly the required marker counts by the cardinality bound. Their horizontal lists are identical. Equal chart sizes supply the pure $s$ zero; summing the vanishing horizontal moments with or without the $s$ phase supplies all required mixed orders involving $s$. Since $m\mid |H|$, the $s$-valuation is exactly one. The opposite shore is handled by the same argument with its roles reversed. This proves the forward implication and the asserted common-complement property.

\section{Reverse implication in terminal coordinates}
The following specialization of the digit-slicing method of \cite{hulietal} also records the route used in the formalization; the unrestricted reverse result in that reference already implies our reverse statement.
\begin{lemma}[Terminal common complement]\label{lem:tileterminal}
Let $H=C_N$, $s$ a prime coprime to $N$, and $P\oplus Q=C_s\times H$. Rename the factors so that $s\mid |Q|$. Write $E_i,C_j$ for their literal horizontal slices. Then the $E_i$ are disjoint, $D=\bigsqcup_i E_i$, and $D\oplus C_j=H$ for every $j$. The $C_j$ all have the same positive size.
\end{lemma}
\begin{proof}
The pure nontrivial $s$ Fourier moment vanishes on one factor, which is equivalent to equality of its slice sizes. Since $|P||Q|=sN$, exactly one factor can be divisible by $s$; name it $Q$. Let $U_{ij}=1_{E_i}*1_{C_j}$ in the integer group algebra of $H$. The original tiling states $\sum_{i+j=c}U_{ij}=1_H$ for each $c\in C_s$, so each $U_{ij}$ has coefficients zero or one.

For each character of $H$, adjoining a primitive $s$ character forces the corresponding moment of $P$ or $Q$ to vanish. Relative $s$-coefficient comparison forces its horizontal slice moments to agree. Thus the Fourier transform of $U_{ij}-U_{i'j}-U_{ij'}+U_{i'j'}$ vanishes at every character of $H$, and the rectangle identity holds in the integer group algebra.

At each fixed $h\in H$ the $s\times s$ binary table $U_{ij}(h)$ is additive and has sum one on each cyclic diagonal. If two rows differ, their difference is nonzero constant, so the rows are respectively all one and all zero; all rows are constant and exactly one row is all one. Otherwise all rows coincide and exactly one column is all one. Thus $U_{ij}=f_i+g_j$, where the indicator masks $f_i,g_j$ are mutually disjoint and their unions $X_*,Y_*$ partition $H$. Since $|C_j|$ is constant, taking total mass shows all $|g_j|$ equal, so $s\mid |Y_*|$.

The convolution products give $U_{i0}U_{0j}=U_{ij}U_{00}$. Substitution and simplification give $(f_i-f_0)(g_j-g_0)=0$ in the commutative group algebra. Summing in $i,j$ and reducing modulo $s$ yields $X_*Y_*=0$. Also $1_H Y_*=|Y_*|1_H=0$ modulo $s$, hence $Y_*^2=0$ there. But $\F_s[H]\cong\F_s[T]/(T^N-1)$ is reduced, since $s\nmid N$ and the defining polynomial is squarefree. It follows that the binary mask $Y_*$ is identically zero. Thus $U_{ij}=f_i$ for every $j$, and $\sum_i 1_{E_i}*1_{C_j}=1_H$. Each $C_j$ is nonempty, so overlap between any two $E_i$ would give multiplicity at least two. Their disjoint union therefore tiles with every $C_j$, as claimed.
\end{proof}
For two-primary $H$, the classical CM necessity for tiles applies to $D$ and all $C_j$ \cite{cm}. Complementary factors have disjoint pure-order lists partitioning all available pure prime-power orders: each order is a zero of one factor by the tiling Fourier identity, and the cardinality valuations permit no overlap or surplus. Thus all $C_j$ have the same pure profile, complementary to that of $D$.

Since $P$ projects injectively to the tile $D$, an ordinary spectrum of $D$ with trivial $s$ character is a spectrum of $P$. For $Q$, equal chart sizes give its pure $s$ zero. Each $C_j$ is CM, with the just-proved same horizontal pure lists; summing its vanishing pure and mixed moments, with or without an $s$ phase, supplies every required CM moment of $Q$. Its cardinality is $s|C_j|$, so the CM cardinality condition also holds. The usual reflected digit spectrum for CM sets gives an ordinary spectrum of $Q$. This proves the reverse implication of Theorem~\ref{thm:main}.

\section{Formal verification and scope}
The companion Lean~4 development checks the literal nonempty equivalence for standard cyclic characters. The forward proof uses the weighted two-primary rank and category-separation modules, the two terminal-prime cases, and the genuine horizontal common-complement lift. The two-primary endpoint used in the forward proof is independently formalized, including the component induction of Song and Wang \cite{songwang}; the reverse direction uses the terminal-coordinate lemma and the two-primary CM endpoint. In particular, neither the forward proof nor the reverse proof is conditional on a user-supplied abstract spectral or tiling oracle in the final declarations.

The final module is \texttt{PaqBRC.PaqbrBatch91H1}. The declarations \texttt{paqbr\_cyclic\_iff91H1} and \texttt{paqbr\_cyclic\_iff91H1\_terminal} correspond respectively to the ordered-prime version and the arbitrary odd terminal-prime version. The types quantify actual finite sets in the cyclic group, the standard additive character, and unique translational decomposition. The only axioms in the supplied checks of the final declarations are \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; no \texttt{sorryAx} remains. The accompanying archive at \url{https://doi.org/10.5281/zenodo.25688500} pins the Lean and Mathlib version, source files, and verification instructions. Independent archive replay is separate from the supplied compilation logs.

The method does not solve the case of three arbitrary repeated prime powers: a new mechanism is required to supply genuine reductions at general digit layers, rather than the single-level terminal-prime charts used here.

\noindent\textit{Disclosure.} The proof and manuscript were developed with AI assistance under the author's direction. The accompanying machine-checked source is provided for reproducibility.
\end{document}